\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.5cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{17,67,122}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hyperfootnotes=false,
pdftitle={Exceptional lattices for Hermite Gabor frames at fixed area},
pdfauthor={Ziming Wang}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\Q}{\mathbb Q}
\newcommand{\KK}{\mathcal K}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\G}{\mathcal G}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]\emergencystretch=1em
\title{\bfseries Exceptional lattices for Hermite Gabor frames\\at fixed area}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-2.1em}
\thispagestyle{plain}
\begingroup
\renewcommand*\thefootnote{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 42C15.
Secondary 11J89, 14K25, 33E05.\newline
\textit{Key words and phrases.} Gabor frames, Hermite functions, theta functions, elliptic periods.}
\endgroup
\begin{abstract}
Fix a Hermite function $h_n$ and a reduced rational area $p/q<1$.
If $n$ is odd and $q=p+1$, the known parity obstruction excludes
every lattice of that area. In all other cases we prove that, up
to rotation, only finitely many lattices of that area fail to give
a Gabor frame with window $h_n$. We construct a finite test by
polynomial sign conditions in two real shape coordinates, with
computable real coefficients. The proof uses the functional
transcendence theorem of Bakker and Tsimerman to show that the
rank equations and their reflections have isolated common zeros
at all exceptional real configurations.
\end{abstract}
\begingroup\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
Let $\Lambda$ be a lattice of rank two in the time--frequency plane.
For $g\in L^2(\R)$ write
$$
 \mathcal T(s,\xi)g(t)=e^{2\pi i\xi t}g(t-s),\quad
 \G(g,\Lambda)=\{\mathcal T(s,\xi)g:(s,\xi)\in\Lambda\}.
$$
This system is a frame for $L^2(\R)$ if there are constants
$0<A\le B<\infty$ such that every $f\in L^2(\R)$ satisfies
$$
 A\|f\|_2^2\le
 \sum_{(s,\xi)\in\Lambda}|\langle f,\mathcal T(s,\xi)g\rangle|^2
 \le B\|f\|_2^2.
$$
The area $\alpha$ of a fundamental parallelogram of $\Lambda$
is the reciprocal of its density. We study the effect of changing
the shape of the parallelogram while keeping $0<\alpha<1$ fixed.
Our windows are the Hermite functions
$$
 h_n(t)=(-1)^n e^{\pi t^2}\frac{d^n}{dt^n}e^{-2\pi t^2}
       =P_n(t)e^{-\pi t^2},\quad n=0,1,\ldots .
$$
We call $\Lambda$ exceptional at order $n$ if $\G(h_n,\Lambda)$
fails to be a frame. Rotations of the lattice preserve this
property by metaplectic covariance \cite[\S2.2]{LST}.
We include the calculation in Section~\ref{sec:fibers}.

For rectangular lattices, the conjecture recorded by Gr\"ochenig
\cite{Gro}, recalled in \cite[\S1.1]{LST}, predicted that the only
exceptions below area one would occur for odd orders at the areas
$p/(p+1)$. These particular exceptions follow from the odd-window
obstruction of Lyubarskii and Nes \cite{LN}, extended to arbitrary
lattices by Faulhuber \cite{Fa}. For the first Hermite function,
Liehr, Shafkulovska and Taylor \cite[Theorem~1.1]{LST} established
the classification at rational densities on all lattices.
Faulhuber and Petersen \cite{FP} obtained the full rectangular
classification by studying Wronskians of translates. For higher
orders the prediction fails. Lemvig \cite{Lem17} found additional
exceptions for $n\equiv2,3\pmod4$. The results of Horst, Lemvig
and Videb{\ae}k \cite[\S5]{HLV} give additional exceptions at
every order $n\ge2$.

Which shapes can be exceptional on a specified area level?
Two results narrow the question considerably. Lemvig
\cite[Theorems~1 and 2]{Lem} proved for rectangular lattices that
a nonzero polynomial of degree at most $n$ times a real Gaussian
gives a frame if the area below one is irrational or if it is
$p/q$ in lowest terms with $q-p>n$. The working manuscript in
Park's repository \cite[Theorem~A]{Park} gives the corresponding
sufficient conditions for complex Gaussian exponents and arbitrary
lattices. In the remaining range it considers, in particular, the
existence of a failing window in a space of polynomial multiples
of a Gaussian. That window can depend on the lattice. Here we
keep $h_n$ fixed throughout.

The remaining rational areas have $1\le q-p\le n$. For a rectangular
lattice one can vary the aspect ratio. For a general lattice one
must also vary a shear parameter. Even if the exceptions at each
fixed shear were finite, the exceptional set could contain a curve.
We exclude these curves by complexifying the rank equations
simultaneously with their conjugates.

\subsection{Main results}
\begin{theorem}\label{thm:finite}
Fix $n\ge0$ and coprime positive integers $p<q$. If $n$ is odd and
$q=p+1$, every plane lattice of area $p/q$ is exceptional at order $n$.
In every other case only finitely many rotation classes of such
lattices are exceptional.
\end{theorem}

The distinction at $q=p+1$ is essential even at a single area.
For instance, at area $1/2$ all lattice shapes fail for $h_3$.
The square lattice of area $1/2$ fails for $h_2$ by
\cite{Lem17}. The theorem confines the exceptions for this window, even among
all shears, to finitely many rotation classes.

For the shape coordinates choose a shortest nonzero vector, rotate
it to $(0,b)$ with $b>0$, and complete it to a basis
$(a,\kappa a),(0,b)$ with $a>0$ and $|\kappa|a\le b/2$.
These choices are possible since a shortest vector is primitive.
For $\alpha=ab=p/q$ take
\begin{equation}\label{eq:shape}
 u+iv=\frac{p^2}{b^2}(-\kappa+i).
\end{equation}
Thus $|u|\le pq/2$. From $b^2\le a^2+(\kappa a)^2$ we get
$b^2\le2\alpha/\sqrt3$, so $v\ge\sqrt3\,pq/2$.
Any choices in the reduction can be used.

\begin{theorem}\label{thm:test}
In the finite cases of Theorem~\ref{thm:finite}, one can construct
from $n,p,q$ a finite Boolean combination of real polynomial sign
conditions in $u,v$ which holds precisely for the exceptional lattices
in these coordinates. The coefficients are computable real numbers.
\end{theorem}

For a rectangular lattice $a_0\Z\times b_0\Z$ we may rotate the
shorter basis vector to the vertical axis. Thus the two coordinates
become $u=0$ and $v=p^2/\min(a_0,b_0)^2$. Substitution and clearing
positive denominators give a univariate sign test on each branch
of $a_0 b_0=p/q$. The two branches meet at the square lattice.

The coefficients of the test are generated without first finding
the exceptional points. Evaluating the signs requires exact real
comparisons. Numerical approximations to arbitrary real inputs
alone need not decide equality in finite time.

\begin{corollary}\label{cor:global}
Among all plane lattices of area below one, modulo rotations, the
exceptional set at any fixed order consists of a locally finite
set together with all shapes at the areas $p/(p+1)$ if the order
is odd. For even orders only the locally finite set occurs.
\end{corollary}

\subsection{Organization}
Section~\ref{sec:fibers} derives the rank equations and excludes
lattices with a very short vector. We also give the translated
Wronskian argument for the two sufficient conditions above because
we need its rational part at complex phases. Section~\ref{sec:alg}
replaces the phases by a point on an elliptic curve and one further
coordinate. Section~\ref{sec:periods} gives lower bounds for the
transcendence degrees of the resulting period fields.
In Section~\ref{sec:arcs} a hypothetical arc of rank loss gives
incompatible upper bounds. Section~\ref{sec:test} constructs the
sign conditions by boundary integration and real quantifier
elimination.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item $\HH$ denotes the upper half-plane. We write $d=q-p$ and $m=pq$.
\item Our Fourier transform has kernel $e^{-2\pi it\xi}$.
All matrix ranks in the proof are over $\C$.
\item Statements of algebraicity about varying functions refer to
fields of meromorphic germs over $\C$, after restriction to a smaller
disk when necessary.
\end{itemize}

\section{Rank loss for a polynomial times a Gaussian}\label{sec:fibers}
\subsection{The lattice and the two phase variables}
For a rotation with matrix
$\left(\begin{smallmatrix} c&s\\-s&c\end{smallmatrix}\right)$
and $s\ne0$, consider the unitary operator initially defined on Schwartz functions by
$$
 U_{c,s}f(t)=|s|^{-1/2}\int_{\R}
 e^{\pi i(c(t^2+y^2)-2ty)/s}f(y)\,dy.
$$
It is the composition of two chirp multipliers, a Fourier transform
and a unitary dilation. Translation of $y$ in this integral shows
that $U_{c,s}\mathcal T(x,\xi)$ agrees with
$\mathcal T(cx+s\xi,-sx+c\xi)U_{c,s}$ up to a scalar of modulus one.
To check the action on the window, complete the square with
$1-ic/s$ as the Gaussian coefficient in the integral. For
$H(t,z)=e^{-\pi t^2+4\pi tz-2\pi z^2}$ this gives
$$
 U_{c,s}H(\cdot,z)(t)=|s|^{-1/2}(1-ic/s)^{-1/2}H(t,(c-is)z).
$$
Since $\partial_z^nH(t,0)=h_n(t)$, each $h_n$ is an eigenfunction.
For $s=0$ the same conclusion follows using the identity or
reflection. This proves the asserted rotation invariance.

For the basis in \eqref{eq:shape}, multiplication by
$e^{-\pi i\kappa t^2}$ removes the shear. Up to constant phases
we obtain the rectangular system with spacings $a,b$ and window
$$
 g(t)=P_n(t)e^{-Ct^2},\quad C=\pi(1+i\kappa).
$$
The polynomial $P_n$ has degree $n$, parity $(-1)^n$, and simple
real roots $\xi_1,\ldots,\xi_n$. Indeed, integrating by parts gives
orthogonality to all lower degree polynomials with weight $e^{-2\pi t^2}$.
The product of the linear factors at the real sign changes would
contradict this orthogonality if there were fewer than $n$ changes.
For even $n$ no root is zero. Write
$$
 R_n(t,U)=\prod_{\nu=1}^n(t-\sqrt U\,\xi_\nu).
$$
By parity $R_n$ is a polynomial in $t,U$, with $R_0=1$.

For the moment let $g$ be any nonzero polynomial times a Gaussian
with $\re C>0$. Set $x=bt$ and let the pre-Gramian be
$$
 A(x)_{jk}=g((x+j\alpha-k)/b),\quad j,k\in\Z.
$$
The frame property is equivalent to a uniform lower bound on
$A(x)$ acting on $\ell^2(\Z)$ for $0\le x\le1$. Indeed Parseval
in the modulation variable gives the coefficient energy as
$$
 b^{-1}\int_0^{1/b}\sum_{j\in\Z}
 \left|\sum_{k\in\Z} f(t-k/b)\overline{g(t+aj-k/b)}\right|^2\,dt .
$$
To see this, first take bounded inputs of compact support. Replace
the translation index by its negative and split the integral for
each coefficient into intervals of length $1/b$. The exponentials
at frequencies $b\Z$ have squared norm $1/b$ on each interval.
The map $f\mapsto(f(t-k/b))_{k\in\Z}$ is unitary from $L^2(\R)$
onto $L^2([0,1/b],\ell^2(\Z))$. The absolute row and column sums
of $A(x)$ and its $x$-derivative are uniformly bounded by Gaussian
decay. Schur's test gives both the upper bound needed for the
extension by density and continuity in operator norm. Conjugating
the input vectors, we may therefore test the lower bound on $A(x)$
itself. Testing fibers supported on small intervals gives the
necessity of a uniform bound, including at the endpoints.

When $\alpha=p/q$, write the rows as $j+qr$ and columns as $l+ps$.
The blocks depend on the difference $s-r$. Fourier
series on the block indices give the $q$ by $p$ matrix
\begin{equation}\label{eq:unscaled}
 A_{jl}(x,w)=\sum_{v'\in\Z} w^{v'}
   g((x+j\alpha-l-pv')/b),
 \quad 0\le j<q,\quad 0\le l<p .
\end{equation}
On a block mode $w^s$ the output has the factor $w^r$, which fixes
the sign of the exponent in \eqref{eq:unscaled}. By Gaussian decay the
matrix is holomorphic on $\C\times\C^*$. The least singular value
is continuous on the compact set $0\le x\le1$, $|w|=1$.
Consequently the frame criterion is full column rank for every
real $x$ and every $w$ on the unit circle. The shifts $x\mapsto x+1$
and $x\mapsto x+\alpha$ permute the columns and rows, respectively,
up to nonzero factors. In particular rank is periodic in $x$ with
period $1/q$ by B\'ezout's identity.

If $g$ is odd and $q=p+1$, take $x=0,w=1$. Simultaneous index
negation modulo $q,p$ changes the sign of each entry. Thus the even
column vectors, of dimension $\lfloor p/2\rfloor+1$, map into the
odd row vectors, of dimension $\lfloor(q-1)/2\rfloor$. This proves
the full obstruction of Theorem~\ref{thm:finite}.

Now write $\tau=u+iv$ as in \eqref{eq:shape} and set
$$
 \sigma=-\overline\tau,\quad U=\frac{2i}{\tau+\sigma}=\frac{b^2}{p^2},
 \quad x=pX,\quad w=e^{-2\pi iY},\quad c_{jl}=j/q-l/p .
$$
Changing the sign of $v'$ in \eqref{eq:unscaled} for the sheared
Hermite window and dropping a common nonzero factor gives the matrix
\begin{equation}\label{eq:M}
 M_{jl}(\tau,X,Y,U)=\sum_{h\in\Z}e^{2\pi iY h}
 R_n(X+c_{jl}+h,U)\,e^{\pi i\tau(X+c_{jl}+h)^2}.
\end{equation}
All entries are holomorphic for $\tau\in\HH$ and $X,Y,U\in\C$
by locally uniform Gaussian bounds. Both phases may be reduced
modulo $\Z$ for the purpose of rank. Complexify the four real
parameters $u,v,X,Y$, so that $\tau=u+iv,\ \sigma=-u+iv$ now vary
independently in $\HH$. The joint equations require rank below
$p$ for both matrices
\begin{equation}\label{eq:joint}
 M(\tau,X,Y,U),\quad M(\sigma,X,-Y,U),
 \quad U=\frac{2i}{\tau+\sigma}.
\end{equation}
At real configurations these matrices are conjugate.
Our main step will be to show that every real solution is isolated
even among complex solutions, outside the full obstruction.

\subsection{A Wronskian test}
We use the translated Wronskians of \cite{FP,Lem,Park}. We need
the argument with both phases complex and without a restriction
on the imaginary part of the Gaussian coefficient. Suppose that
\eqref{eq:unscaled} has a nonzero kernel vector for
$g(t)=P(t)e^{-Ct^2}$, $\re C>0$,
and $\deg P=h_0$. Here the phases in \eqref{eq:unscaled}
may be complex with $w\ne0$. Extend the vector by $v_{l+pj}=w^jv_l$ and set
$$
 \beta=C/b^2,\quad \omega=i\pi/\beta,\quad
 F(z)=\sum_{l\in\Z}v_l e^{-\beta(z-l)^2}.
$$
The series is entire and not identically zero. In fact
$e^{\beta z^2}F(z)$ at $z=i\theta/(2\beta)$ is a Fourier series
with coefficients $v_l e^{-\beta l^2}$. The triangular leading
terms of the derivatives of a Gaussian give a constant coefficient
operator $Q(\partial_z)$ of order $h_0$ with
$Q(\partial_z)e^{-\beta z^2}=P(z/b)e^{-\beta z^2}$. The kernel
condition gives $Q(\partial_z)F(x+j\alpha)=0$ for $0\le j<q$.
The first of the two identities
\begin{equation}\label{eq:autom}
 F(z+p)=wF(z),\quad
 F(z+\omega)=e^{-\pi i\omega-2\pi iz}F(z)
\end{equation}
extends the relation to every $j\in\Z$. For the second one use
$\beta\omega=\pi i$ and $e^{2\pi i l}=1$. We have $\im\omega>0$.

Let $W$ be the Wronskian of $F(z+j\alpha)$, $0\le j<q$.
Translation by $\omega$ followed by multiplication by
$e^{\pi i\omega+2\pi iz}$ gives distinct eigenvalues
$e^{-2\pi i j\alpha}$ on these nonzero functions. They are independent.
At any point choose a basis with increasing vanishing orders
$s_0<\cdots<s_{q-1}$. The leading determinant in the Wronskian is,
up to nonzero factors, the Vandermonde in the $s_i$ written in
falling factorials. Hence $W\not\equiv0$ and its order is
$\sum_i(s_i-i)$. At $x$ no element of this space can have order
exactly $h_0$, since the top coefficient of $Q$ is nonzero and the
lower derivatives of such an element vanish. If $h_0<q$ this forces
$s_i\ge i+1$ for $i\ge h_0$. Thus the order of $W$ at $x$ is at least
$q-h_0$.

Cyclic permutation gives $W(z+\alpha)=(-1)^{q-1}wW(z)$.
Under $z\mapsto z+\omega$ the common multiplier on the columns and
the triangular product rule give
$$
 \frac{W'}{W}(z+\omega)=\frac{W'}{W}(z)-2\pi i q .
$$
On a period cell with no zeros on its boundary, the integrals on
the two edges parallel to $\omega$ cancel. The two remaining edges
give $2\pi i q\alpha$. There are therefore exactly $p$ zeros with
multiplicity. We conclude that rank loss requires
\begin{equation}\label{eq:degree}
 h_0\ge d .
\end{equation}
This also applies to \eqref{eq:M} with any polynomial in place of
$R_n$, even at complex $X,Y$, by rescaling to $b=1$ and
$C=-\pi i\tau/p^2$ in \eqref{eq:unscaled}.

\subsection{Irrational areas}
We include the irrational case for use in
Corollary~\ref{cor:global}. The argument is a complex-width
version of the method in \cite[Proposition~2.1 and Theorem~1]{Lem}.
The assertion for general lattices also appears in \cite[Theorem~A]{Park}.

If the lower frame bound fails, for each large integer $L$ choose
a real $x$ and a unit vector $v\in\ell^2$ with
$\|A(x)v\|_2<L^{-1}$. Fix a nonzero smooth function $\chi$ supported
in $[-1,1]$. For $s\in\R$ multiply the input by
$\chi((k-s)/L)$ and the output by $\chi((x+j\alpha-s)/L)$.
Write $v^s$ for the cut input. Then
$$
 \int_\R\|v^s\|_2^2\,ds=L\|\chi\|_2^2,\quad
 \int_\R\|A(x)v^s\|_2^2\,ds\le C_g/L.
$$
For the second bound, the cut output contributes at most
$\|\chi\|_2^2/L$ before the triangle inequality. For the discrepancy
apply weighted Cauchy--Schwarz in each row with weights $|A(x)_{jk}|$.
The integral of the squared cutoff difference is at most
$\|\chi'\|_2^2|x+j\alpha-k|^2/L$. The absolute row sums and the
column sums with this quadratic weight are uniformly bounded for
the fixed spacings.

Choose $s$ with $\|A(x)v^s\|_2\le C_g L^{-1}\|v^s\|_2$ and $v^s\ne0$.
Divide by the largest coefficient in modulus to get an input of
supremum norm one with output bounded by $O_g(L^{-1/2})$ in that
norm, since its support has at most $2L+1$ entries. Center at a
maximizing index $k_0$ and translate row indices by $j_0$ so that
$x+j_0\alpha-k_0\in[0,\alpha]$. A pointwise convergent subsequence
of these inputs and convergence of the new phases give a nonzero
bounded vector in the kernel of $A(x_*)$ for some $x_*$, by dominated
convergence in each row.

Define $F$ from this bounded vector as above. The second identity
in \eqref{eq:autom} still holds. For any integer $J>h_0$ use the
Wronskian $W_J$ of the first $J$ translates. Their eigenvalues are
distinct by irrationality. At every point of
$x_*+\alpha\Z+\omega\Z$ the order of $W_J$ is at least $J-h_0$,
using the derivative relation on the real row points and the
quasiperiodicity of the Wronskian. For $z=t+is$ and
$\beta=A_0+iB_0$, completing the square gives
$$
 |e^{-\beta(z-l)^2}|=
 \exp\left(-A_0(t-l-B_0s/A_0)^2+\pi s^2/\im\omega\right).
$$
The $i$th derivative of $F$ is bounded by
$C_i(1+|s|)^i e^{\pi s^2/\im\omega}$ by summing the translated
Gaussian. For a disk of radius $R$ centered at any $z_*$ with
$W_J(z_*)\ne0$, write $n_J(R)$ for the number of zeros counted with
multiplicity. The circle average of the square of the imaginary part
is $(\im z_*)^2+R^2/2$. Hence Jensen's formula gives
$$
 \int_0^R n_J(r)\,\frac{dr}{r}
 \le \frac{\pi J R^2}{2\im\omega}+O_J(\log(2+R)).
$$
Counting the points of $x_*+\alpha\Z+\omega\Z$ by covering with
fundamental cells gives
$n_J(r)\ge (J-h_0)\pi r^2/(\alpha\im\omega)-O_J(r+1)$ for $r\ge1$.
After integration we obtain $(J-h_0)/\alpha\le J$. Letting
$J\to\infty$ would give $\alpha\ge1$.

\subsection{A uniform bound near the cusp}
Faulhuber, Shafkulovska and Zlotnikov \cite[Theorem~1.1]{FSZ}
give quantitative regions of frame parameters for rectangular
lattices as the order grows. We fix the order and the reduced area,
including areas above $1/2$. We need a bound independent of
the shear and effective in these fixed data.
\begin{lemma}\label{lem:cusp}
Unless $d=1$ and $n$ is odd, there is a rational $\delta>0$,
computable from $n,p,q$, such that \eqref{eq:unscaled} for the
sheared Hermite window has full column rank for all real $x$,
$|w|=1$, $0<b\le\delta$ and all $\kappa\in\R$.
\end{lemma}
\begin{proof}
For $d>n$ use \eqref{eq:degree}, so take $n\ge1$.
Use \eqref{eq:unscaled}, with monic polynomial part, and write $x=t$.
For each integer $j$ choose a sample $y_j\in t+\alpha\Z$ with
$y_{j+p}=y_j+p$, increasing with $j$. Thus the gaps are at least
$\alpha$ and the first $p$ samples give distinct rows modulo $q$,
up to factors of modulus one. Set $s_j=y_j-j$, and suppose
$|s_j|\le2$. Write $\bar s$ for their mean over a period.

Expanding the determinant on these rows gives one term for each
list $l=(l_0,\ldots,l_{p-1})$ of integers with distinct residues
modulo $p$. With
$S(l)=\sum_{j=0}^{p-1}(y_j-l_j)^2$ the modulus of the term, after
multiplication by $b^{np}$, is
\begin{equation}\label{eq:assignment}
 e^{-\pi S(l)/b^2}
 \prod_{j=0}^{p-1}\prod_{\nu=1}^n|y_j-l_j-b\xi_\nu|.
\end{equation}
In particular the shear does not enter the absolute values.

Extend $l$ by $l_{j+p}=l_j+p$. An adjacent inversion can be
exchanged, together with all its periodic copies, decreasing the
cost by $2(y_{j+1}-y_j)(l_j-l_{j+1})\ge2\alpha$.
For a pair across the boundary compute $S$ over a period containing
both indices. No inversion occurs for $p=1$.
Since $S(l)$ is coercive there is a minimizer, and every minimizer
is increasing. For an increasing list the $p$ positive integral
gaps in a period sum to $p$, so $l_j=j+v'$ with an integer $v'$.
Its cost satisfies
$$
 S_{v'}-S_0=p((v')^2-2v'\bar s).
$$
Thus all unordered lists have a gap at least $2\alpha$ from
the minimum $S_*$. If a set of terms has gap at least $\Delta>0$,
its total absolute contribution in \eqref{eq:assignment}, divided
by $e^{-\pi S_*/b^2}$, is at most
$$
 C_1 e^{-\pi\Delta/(2b^2)}\quad(0<b\le1).
$$
Indeed choose a rational $R\ge1$ above the root moduli. Since
$S_*\le4p$ and $S(l)\ge |l|^2/2-\sum_{j=0}^{p-1}(j+2)^2$,
one can take any rational upper bound $C_1$ on
$$
 \exp\left(\frac{\pi}{2}\left(4p+\sum_{j=0}^{p-1}(j+2)^2\right)\right)
 \sum_{l\in\Z^p}(p+2+R+|l|)^{np}e^{-\pi|l|^2/4}.
$$
Group by $\max |l_j|$ and majorize the tail by a geometric series.
The polynomial coefficients are computable by the defining formula
for $h_n$, and a coefficient bound suffices to obtain $R$.

For $d\ge2$ let $\varepsilon=(d-1)/(4q)$ and choose the unique
$y_j\in[j+\varepsilon,j+\varepsilon+\alpha)$.
The displacements, when sorted, have spacing $1/q$ because the $p$
residues of $-j$ modulo $\alpha$ are equally spaced. Consequently
$$
 0<\bar s\le\varepsilon+(p+1)/(2q)<1/2 .
$$
Only $v'=0$ minimizes, with gap
$\Delta=\min(2\alpha,p(1-2\varepsilon-(p+1)/q))$ to all other terms.
For $bR<\varepsilon/2$ the minimizing product is at least
$(\varepsilon/2)^{np}$, which exceeds the tail for small $b$.

Let $d=1$ and $n$ be even. By the phase period assume
$|t|\le1/(2q)$. For each integer $L$ assign the displacements
$$
 t+j'/q,\quad L\le j'\le L+p-1,
$$
to the indices $j$ by $j'\equiv-j\bmod p$. Then
$y_j=j+t+j'/q$ is a sample since $q=p+1$, and the list is
increasing since the displacement range is shorter than one.
For $1-p\le L\le0$ one has $|\bar s|\le p/(2q)$,
so only $v'=0$ minimizes with gap at least
$\Delta=\min(2\alpha,p/q)$. Suppose rank drops. For each block
a factor $|t+j'/q-b\xi_\nu|$ must be at most
$$
 e_b=(C_1e^{-\pi\Delta/(2b^2)})^{1/(np)}.
$$
For $bR+e_b<1/(4q)$ this forces $j'=0$, since $|t|\le 1/(2q)$.
Such a factor must occur in every block. Let $\rho>0$ be a rational
lower bound on the root moduli, obtained from the reciprocal
polynomial. If $e_b<b\rho/2$, we get
$b\rho/2\le |t|\le bR+e_b$.

The block $L=1$ has mean $1/2+t$. Retain the two ordered
assignments $v'=0,1$. Their smaller cost is $S_*$, and the
quadratic formula for $S_{v'}$ shows that all other ordered
assignments have gap at least $p/q$. In both retained terms the
unperturbed distances $|j'/q-v'|$, $1\le j'\le p$, are at least
$1/q$ and at most one. When $2bR+e_b<1/(2q)$ the two polynomial
products thus lie between $(2q)^{-np}$ and $2^{np}$.
But $|S_1-S_0|=2p|t|\ge pb\rho$, so cancellation is impossible if
$$
 2^{np}e^{-\pi p\rho/b}+e_b^{np}<(2q)^{-np}.
$$
All requirements are strict at sufficiently small $b$ and persist
on decreasing $b$ once $b^2<\pi\Delta/(np)$, since then $e_b/b$
is increasing. Search dyadic endpoints and interval precisions in
parallel to certify such a $\delta$. This proves the lemma.
\end{proof}

\subsection{Finiteness with fixed complex parameters}
\begin{lemma}\label{lem:fixed}
Fix $\tau\in\HH$ and for now let $U\in\C$ be independent.
For each $U$ the pairs $X,Y$ giving rank loss in \eqref{eq:M}
are finite modulo integral shifts in each coordinate.
For $d\ge2$ the set of $U$ admitting rank loss is bounded.
\end{lemma}
\begin{proof}
Write $X=T+h$ and $Y=Y_0-\tau h$, where $T,Y_0$ are real.
The two conditions $\im h=\im X$ and
$\im(\tau h)=-\im Y$ determine $h$ uniquely.
We may take $T,Y_0$ modulo integers. Expansion of the exponential
in the shifted variable in \eqref{eq:M} gives $e^{2\pi i\tau h k}$
for summation index $k$, which cancels the factor $e^{-2\pi i\tau h k}$ in
the phase of the $k$th summand. The remaining exponential factor
$e^{\pi i\tau h^2+2\pi i\tau h(T+c_{jl})}$ splits into a scalar
and invertible row and column multipliers. We thus obtain the
matrix at real phases $T,Y_0$ with polynomial $R_n(t+h,U)$.
For $U$ bounded and $|h|\to\infty$, division by $h^n$ gives uniform
convergence to the pure Gaussian matrix on the real phase torus.
This follows coefficient by coefficient and by Gaussian summability.
The limit has full rank by \eqref{eq:degree}. Thus $h$ stays bounded
on the rank deficient set above compact $U$-sets. Modulo integer
translations the two complex phases lie in $(\C^*)^2$, and for
fixed $U$ the rank deficient set there is compact and analytic.
It is finite by the maximum principle on analytic sets, since the
coordinates separate points \cite[Chapter~II, Theorem~5.9]{Dem}.

If $|U|\to\infty$, the roots $\sqrt U\,\xi_\nu-h$ of the shifted
polynomial separate pairwise. On a subsequence at most one stays
bounded, and we may assume this one converges if present.
Divide each factor with escaping root by its constant term.
Every limit polynomial so obtained is nonzero of degree at most
one. Taking a convergent subsequence of real phases would therefore
give a rank deficient matrix for a polynomial of degree at most one,
which contradicts \eqref{eq:degree} when $d\ge2$.
\end{proof}

\section{Algebraic coordinates for the phases}\label{sec:alg}
\subsection{The rank locus on an elliptic curve}
In a family of theta matrices the phase variables need not be
algebraic over the field of the invariants of the curve. Instead
we use an elliptic point and a logarithmic derivative corrected
by one of the phases. We will recover the constraint on the phases
by comparing periods in Section~\ref{sec:periods}.

Write $L_\tau=\Z+\tau\Z$ and $E_\tau=\C/L_\tau$.
Use the Weierstrass functions $\wp_\tau,\zeta_\tau$ and invariants
$g_{2,\tau},g_{3,\tau}$ for $L_\tau$.
Our $\eta_\tau$ is the increment of $\zeta_\tau$ along the full
period $1$. The increment along $\tau$ is
$\tau\eta_\tau-2\pi i$ by the Legendre relation.
We use the conventions of \cite[\S\S23.2, 23.6, 23.10]{DLMF},
with these full periods. Define
$$
 \KK_\tau=\C(g_{2,\tau},g_{3,\tau},\eta_\tau),\quad
 z=\tau X+Y,\quad D=(2\pi i)^{-1}\partial_z,\quad
 \theta_c(z)=\sum_{r\in\Z+c}e^{\pi i\tau r^2+2\pi irz}.
$$
Here $\tau$ may be an analytic parameter and the entries of
$\KK_\tau$ are then germs. The numbers $c_{jl}$ modulo one run
through $\frac1m\Z/\Z$ by coprimality.

Changing variables to $r=h+c_{jl}$ in \eqref{eq:M} gives the
entry $R_n(D+X,U)\theta_{c_{jl}}(z)$ up to the factor
$e^{\pi i\tau X^2-2\pi iY c_{jl}}$, which separates into row and
column factors. We have
$$
 \theta_c(z+1)=e^{2\pi i c}\theta_c(z),\quad
 \theta_c(z+\tau)=e^{-\pi i\tau-2\pi iz}\theta_c(z).
$$
There is just one zero modulo $L_\tau$, at
$r_c=(1+\tau)/2-c\tau$. Indeed the logarithmic derivative counts
one zero as in \eqref{eq:autom}, and pairing opposite half-integers
gives the zero at $r_c$. These points are distinct for distinct
characteristics modulo one. Since $m\ge2$, locally choose a
characteristic $c$ with $\theta_c(z)\ne0$.
Set
$$
 Q=[z/m]\in E_\tau,\quad S=X+D\log\theta_c(z).
$$

\begin{lemma}\label{lem:alg}
In this chart the condition $\rank M<p$ is algebraic in
$Q,S,U$, with coefficients algebraic over $\KK_\tau$.
Along a holomorphic arc of rank loss, $Q$ and $S$ are algebraic
over $\KK_\tau(U)$. If $d\ge2$ then $U$ is algebraic over
$\KK_\tau$. Here algebraicity of a point refers to coordinates
on the cubic $y^2=4x^3-g_{2,\tau}x-g_{3,\tau}$.
If $[z]$ is nontorsion on the arc, then
\begin{equation}\label{eq:zeta}
 \zeta_\tau(z)=\eta_\tau z+2\pi i(S-X)+A,
 \quad A\text{ algebraic over }\KK_\tau(U).
\end{equation}
If $[z]$ is torsion on the arc, then $D\log\theta_c(z)$ is
algebraic over $\KK_\tau$.
\end{lemma}

\begin{proof}
After division by $\theta_c$ the entries take the form
$$
 R_n(D+S,U)\left(\frac{\theta_{c_{jl}}}{\theta_c}\right).
$$
Powers of $D+S$ are compositions, with $X$ held fixed during
differentiation, so $DS=D^2\log\theta_c$.

\medskip
\noindent\textit{The scalar in a theta quotient.}
For $b'\in m^{-1}\Z$ write $f_{b'}(z)=\theta_{b'}(z)/\theta_0(z)$.
This function is periodic for $mL_\tau$. In the coordinate
$Q=[z/m]$ the points of its zero and pole divisors lie over
$[r_{b'}]$ and $[r_0]$ under multiplication by $m$.
They are torsion points, hence algebraic over the field generated
by the two Weierstrass invariants. The quotient is finite and
nonzero at $z=0$ since none of the $r_{b'}$ belongs to $L_\tau$.

The normalized function $f_{b'}(z)/f_{b'}(0)$ is algebraic in the
following precise sense. It is a rational function on the cubic
with coefficients in a finite algebraic extension of
$\C(g_{2,\tau},g_{3,\tau})$. Indeed, take the Riemann--Roch space
of the pole divisor. The zeros impose linear conditions, and
normalizing the value at the origin makes the solution unique.
All conditions are defined over the field after adjoining the
torsion coordinates. For varying $\tau$, take a basis over that
field and work on a subdisk where its members specialize to a
basis. To see that this is possible, the degree of the pole
divisor is constant and positive when $b'\notin\Z$, so the
dimension is its degree by Riemann--Roch. Independence can be
tested by a nonzero minor of the Laurent coefficients at the
poles together with the values at the origin. Avoiding its zeros
and poles suffices. For $b'\in\Z$ the quotient is one.

The scalar $f_{b'}(0)$ can be recovered by translation.
Expanding the characteristic gives
$$
 f_{b'}(z)=e^{\pi i\tau(b')^2+2\pi i b'z}
                 \frac{\theta_0(z+b'\tau)}{\theta_0(z)}.
$$
Since $mb'$ is integral, the product telescopes to
$$
 \prod_{\ell=0}^{m-1} f_{b'}(z+\ell b'\tau)
 =e^{\pi i\tau(mb')^2+2\pi i mb'z}
      \frac{\theta_0(z+mb'\tau)}{\theta_0(z)}=1 .
$$
The translations on the cubic are by torsion points. Thus the
product of the $m$ translated normalized functions is a nonzero
constant defined over the same algebraic extension and equal to
$f_{b'}(0)^{-m}$. This proves algebraicity of the scalar. Taking
$f_{c_{jl}}/f_c$ treats the required quotient. The operator $D$ is
the invariant derivative on the cubic divided by $2\pi i m$.
In coordinates $(x,y)=(\wp_\tau(z/m),\wp'_\tau(z/m))$ that
invariant derivative sends $x$ to $y$ and $y$ to
$6x^2-g_{2,\tau}/2$, so differentiation stays in the same field.

\medskip
\noindent\textit{The logarithmic derivative.}
The increments and poles of the logarithmic derivative give
\begin{equation}\label{eq:theta-zeta}
 \partial_z\log\theta_c(z)=
 \zeta_\tau(z-r_c)-\eta_\tau(z-r_c)+2\pi i(c-1/2).
\end{equation}
Indeed the difference of the two meromorphic functions before
adding the constant is holomorphic and elliptic.
At $r_c+w$, removal of $e^{2\pi i(c-1/2)w}$ from $\theta_c$
leaves an odd function of $w$, by the half-integer pairing.
This gives the indicated regular part.
In particular $D^2\log\theta_c=(-\wp_\tau(z-r_c)-\eta_\tau)/(2\pi i)^2$
and its further derivatives are algebraic functions of $Q$.
All rank equations now have the stated form.

For later use, if $r$ represents a nonzero torsion point of order
$N$ and $Nr=s+t\tau$, then $\zeta_\tau(r)-\eta_\tau r$ is algebraic
over $\KK_\tau$. For $N=2$ this follows by oddness and the increments.
For $N>2$ add $r$ repeatedly up to $(N-1)r$, using the tangent
formula at the first step. The terms besides $(N-1)\zeta_\tau(r)$
are algebraic in torsion coordinates. Compare the result with
$-\zeta_\tau(r)+\eta_\tau(s+t\tau)-2\pi i t$.
This proves the assertion. When $[z]$ is torsion use it on
$z-r_c$ in \eqref{eq:theta-zeta}, which also covers $[z]=0$.
For nontorsion $[z]$, apply the zeta addition formula to $z-r_c$.
Since $[z]=[m]Q$, this gives \eqref{eq:zeta} once the algebraicity
of $Q$ is proved.

\medskip
\noindent\textit{Finiteness of the algebraic fibers.}
For fixed numerical $\tau$ any pair $Q,S$ in our chart comes
from phases. Choose $z$ representing $Q=[z/m]$ and take
$X=S-D\log\theta_c(z)$, $Y=z-\tau X$. Replacing $z$ by
$z+m(k+l\tau)$ replaces $(X,Y)$ by $(X+ml,Y+mk)$. Conversely,
integral shifts of $X,Y$ preserve $S$ and give at most $m^2$
values of $Q$. By Lemma~\ref{lem:fixed} the rank locus in
$(Q,S)$ is therefore finite for fixed $U$.

Suppose $d\ge2$. The image in the affine $U$-line is constructible
by Chevalley's theorem, and Lemma~\ref{lem:fixed} bounds its modulus.
An infinite constructible subset of the line contains a nonempty
Zariski open subset and is unbounded. Hence the image is finite,
and so is the set of triples $(Q,S,U)$.

These conclusions apply over the germ fields as follows. Cover
the relevant part of the cubic by finitely many affine charts,
using regular representatives on principal open subsets. Encode
nonvanishing of the denominators by adjoining the inverse of their
product. For the problem with $U$ prescribed use coefficients in
a finite extension of $\KK_\tau(U)$, and for $d\ge2$ with $U$ a
variable use a finite extension of $\KK_\tau$. Take local branches
at a general point. A positive dimensional solution set over this
field would specialize to one of the same dimension at a general
point of the disk. Indeed a Gr\"obner basis for a degree-compatible
order, the expressions relating it to the generators and the
reductions of the finitely many $S$-polynomials involve finitely
many meromorphic coefficients. Avoid their poles and the zeros
of their nonzero leading coefficients. The initial ideal and hence
the dimension persist. This contradicts pointwise finiteness.
Every coordinate of a solution is therefore algebraic over the
indicated field. This proves the lemma.
\end{proof}

\section{Period fields of one or two elliptic curves}\label{sec:periods}
\subsection{A transcendence degree bound}
Along a holomorphic arc, the quantities in Lemma~\ref{lem:alg}
give upper bounds on transcendence degree. The lower bounds will
come from monodromy over an algebraic model of a field of germs.
This distinction between the disk and the algebraic model is
essential, since the disk itself can be simply connected.

For each of one or two holomorphic moduli $\lambda$ in $\HH$ consider
the field
$$
 F_\lambda=\KK_\lambda(\lambda).
$$
At least one modulus varies. For each curve we may mark a point
$P=[z]$ given by a holomorphic function $z$ on the disk, provided
it is nontorsion as a section. This means that no positive integer
annihilates $P$ identically. For a constant modulus we use only a
nonconstant mark. For each marked curve enlarge $F_\lambda$ by
adjoining
$$
 \wp_\lambda(z),\quad \wp'_\lambda(z),\quad z,\quad \zeta_\lambda(z).
$$
Let $K$ be the compositum of the resulting fields, retaining just
$F_\lambda$ for each unmarked factor. The field $K$ is finitely
generated over $\C$. All entries are meromorphic on a common
subdisk, which we may shrink in the course of the argument.

For each factor take the first cohomology of
$E_\lambda^\circ=E_\lambda\setminus\{O\}$, where $O$ is the origin.
For a marked factor use instead
$$
 H^1(E_\lambda^\circ,\{T,P\}),\quad T=[1/2].
$$
We may pass to a finite algebraic extension of $K$ to specify the
two-torsion point $T$. Choose a branch on a general disk.
Use the direct sum of these cohomology groups, and let $G$ be the
Zariski closure of the monodromy on a smooth algebraic model of
the resulting field over $\C$, restricted to an open set where
all data are defined and sections in each pair are distinct.
Shrinking a smooth model induces a surjection on fundamental groups,
as loops can avoid a proper complex algebraic subset. A finite
extension of the field gives a finite covering after shrinking,
so it changes the monodromy image by at most finite index.
Neither operation changes the dimension of the Zariski closure.
We will use
\begin{equation}\label{eq:BT}
 \trdeg_{\C} K\ge1+\dim G .
\end{equation}

Here is the application of Bakker and Tsimerman
\cite[Theorem~4.25 and Corollary~4.17]{BT}.
Choose a nonconstant modulus $\lambda$ as local coordinate where
its derivative does not vanish. Take $k=\C(\lambda)$ and the
short arc $\gamma(t)=\lambda_*+t$, $0<t<\epsilon$, in that disk.
The arc extends real analytically past its endpoints and is
Zariski dense in the affine line. It therefore defines a stable arc
point by \cite[Lemma~4.6 and Definition~4.7]{BT}. A meromorphic
germ at $\lambda_*$ gives a quotient of holomorphic functions
along a sufficiently short piece of this arc. This embeds our
field, including the chosen finite extension, into the analytic
field $k_\gamma^{\rm an}$ of \cite[Definition~4.18]{BT}.
Indeed representatives need only exist on a shortened arc, and
injectivity follows from the identity theorem. The lifted arc,
given by generators of the field on a general subdisk, is Zariski
dense on the model by the same theorem. We take $\lambda_*$ in
the smooth open set for these finitely many generators and the
chosen branches.

The curve is defined over this field by its Weierstrass equation,
and the two regular differentials $dx/y$, $x\,dx/y$ on the affine
curve have periods
$$
 \begin{pmatrix}
  1&\lambda\\
  -\eta_\lambda&-\lambda\eta_\lambda+2\pi i
 \end{pmatrix}.
$$
They represent a basis since the determinant is nonzero and deleting
one point does not change the first homology of a torus.
For a marked curve the relative homology sequence adds a path
from $T$ to $P$ avoiding $O$. Take lifts starting at $1/2$ and
ending at $z$. Such paths can be chosen locally by continuous
deformation. The differentials lift to classes in relative de Rham
cohomology with zero endpoint cochains. One more class is given
by an endpoint cochain, with sign chosen so that its value on the
path is one. It vanishes on absolute cycles. With these choices
the comparison matrix is
$$
 \begin{pmatrix}
 1&\lambda&z-1/2\\
 -\eta_\lambda&-\lambda\eta_\lambda+2\pi i&
                      -\zeta_\lambda(z)+\eta_\lambda/2\\
 0&0&1
 \end{pmatrix}.
$$
Here $\zeta_\lambda(1/2)=\eta_\lambda/2$ by oddness.
The determinant is $2\pi i$. Changing the path adds integral
combinations of the first two columns to the last column.
Thus all comparison entries belong to the indicated finite
extension. The algebraic pairs define Nori motives over it.
Indeed the marked pair has relative cohomology only in degree
one, by the exact sequence and connectedness of the affine curve.
For an unmarked curve one may take the pair with just the endpoint
$T$, which gives the same first cohomology.
By \cite[Theorem~4.25]{BT} the transcendence degree over $k$
of the field generated by the extension and its comparison
entries is at least the dimension of the relative motivic
Galois group. By \cite[Corollary~4.17]{BT} this is $\dim G$.
Write $K'$ for the finite extension used to define the data
and $\mathcal M$ for this direct sum. Since the comparison entries
belong to $K'$ and $\trdeg_\C k=1$, we obtain
$$
 \trdeg_{\C} K
  =1+\trdeg_k K'(\text{periods of }\mathcal M)
  \ge 1+\dim G .
$$
Here one may take $G$ on the model after the finite extension,
since the change of monodromy has finite index.
This proves \eqref{eq:BT}.

\subsection{Monodromy dimensions}
We list the needed lower bounds for $\dim G$.
For two nonconstant moduli we call the curves isogenous if they
are so over an algebraic closure of the field.
For isogenous curves we compare sections using a fixed isogeny
$\phi$ from the first to the second curve. Independence means that
$\phi P_1,P_2$ have no nonzero integral relation modulo torsion.
\begin{lemma}\label{lem:mono}
The following bounds hold for the direct sums just described.
\begin{enumerate}
\item A nonconstant modulus contributes three dimensions without
a mark and at least five with a nontorsion mark.
\item Two nonconstant moduli giving nonisogenous curves contribute
at least $6+2r$ dimensions with $r=0,1,2$ nontorsion marks.
\item For two nonconstant isogenous curves with two independent
marks the dimension is at least seven. With dependent nontorsion
marks one may use the lower bound five from a single marked factor.
\item A constant curve with a nonconstant mark adds two dimensions
to the bounds in (i).
\end{enumerate}
\end{lemma}
\begin{proof}
We specify the passage to algebraic curves in order to apply
Tropeano's results \cite{Tro}. First pass to a finite cover where
any chosen isogeny is defined, and restrict to a smooth open set.
An isogeny relation for two moduli is equivalent to
$$
 \sigma=\frac{a\tau+b_0}{c\tau+d_0},\quad
 a,b_0,c,d_0\in\Z,\quad ad_0-b_0c>0.
$$
Indeed an isogeny between period lattices gives this relation on
a disk by the locally constant integral map on cycles. Conversely
an inclusion of finite index gives an isogeny, algebraic after
adjoining torsion coordinates and an isomorphism of the quotient
with the target. This can also be tested by the countable family
of modular polynomials, after factoring out integral multiplication.

On the algebraic model the unintended torsion, isogeny and integral
dependence relations are contained in countably many proper closed
subsets. Choose a complex point outside them and outside the loci
where any prescribed nonconstant $j$-function or varying point of a
constant curve has zero differential. Such a point exists by Baire's
theorem. Take a general complete intersection curve through it,
with tangent avoiding the finitely many kernels of those differentials.
For example, in a smooth affine neighborhood take linear sections
with that tangent and use the component through the point.
Normalize and remove finitely many points as necessary. This gives a
smooth quasi-projective complex curve with all required nonconstancy
and independence properties. Its monodromy maps into the monodromy
of the model. In particular, the curve used to compute a lower bound
need not contain the original analytic arc.

For one varying modulus the image on absolute cycles is Zariski
dense in $\SL_2$. After adding level three structure, the map to
the corresponding modular curve is nonconstant and becomes a finite
cover over an open set. Thus its fundamental group has image of
finite index in the level subgroup. A nonconstant modulus gives a
nonisotrivial elliptic scheme, and products of such factors have
no fixed part, since any nonzero constant part projects nontrivially
to at least one factor.

For a marked curve the extra path in relative homology transforms
by addition of an integral cycle. On loops fixing the absolute
cycles, this addition is precisely the change in the elliptic
logarithm of $P-T$. Subtracting $T$ preserves nontorsion and
independence modulo torsion. Dualizing the representation preserves
its dimension as an algebraic group. The single-curve result
recalled in \cite[Theorem~2.3]{Tro} supplies a rank two group of
translations for each nontorsion section on a varying curve.
Its Zariski closure is the full two-dimensional vector group.

For the product of two nonisogenous varying curves the pure group
is $\SL_2\times\SL_2$ by \cite[Theorem~4.1]{Tro}. If both curves
are marked, \cite[Theorem~4.11(2)]{Tro} gives four independent
translations on the kernel of the joint pure action.
For isogenous varying curves the pure action is a graph after
a finite cover, of dimension three. Independent marks then give
four independent translations by \cite[Theorem~4.7(2)]{Tro}.
In both cases the rank four subgroup of the integral lattice is
Zariski dense in the four-dimensional translation space.

There is a distinction when exactly one of two nonisogenous
varying curves is marked. It suffices to work with the Zariski
closure, without computing the image of the integral kernel.
The projection of the joint algebraic group onto the marked
factor is surjective because the image of a homomorphism of
algebraic groups is closed. The same holds for the identity
components. The kernel of the joint projection to the pure
group lies in the standard two-dimensional translation module.
If its identity component were zero, the connected joint group
would be isogenous to a semisimple group. Its connected quotient
on the marked factor would then be semisimple, contrary to the
two-dimensional normal translation subgroup just obtained.
The kernel therefore contains the full standard module by
irreducibility.

For a varying mark on a constant curve, the map from the chosen
algebraic curve to this fixed elliptic curve is nonconstant.
After deleting finitely many branch values and other omitted points,
it induces a subgroup of finite index on fundamental groups.
Its image in the fixed period lattice therefore has rank two.
With one varying modulus, the kernel of the map to the pure
$\SL_2$ is contained in a sum of the trivial translation module
of dimension two and, when the varying factor is marked, the
two-dimensional standard module. Projection of the kernel to the
trivial module is surjective since the semisimple quotient has no
nonzero additive quotient. Its projection to the standard module
when present is surjective by the same single-factor argument as
above. The modules have no common irreducible constituent, so these
dimensions add. This treats the constant factor without applying a
no-fixed-part theorem to it.
\end{proof}

\subsection{Consequences for the period fields}
By \eqref{eq:BT} and Lemma~\ref{lem:mono}(i), for a nonconstant
$\lambda$ the four functions
\begin{equation}\label{eq:independent}
 \lambda,\quad g_{2,\lambda},\quad g_{3,\lambda},\quad\eta_\lambda
\end{equation}
are algebraically independent over $\C$.
If two nonconstant moduli are isogenous as above, let
$N=ad_0-b_0c$ and $h=N/(c\tau+d_0)$. Then
$h=a-c\sigma$, $h\tau=d_0\sigma-b_0$, so multiplication by $h$
induces the isogeny $E_\tau\to E_\sigma$. We have
\begin{equation}\label{eq:isog}
 F_\tau F_\sigma/F_\tau\text{ is algebraic}.
\end{equation}
To see this, let $A$ be the kernel of that isogeny. Comparison
of principal parts and constants at the origin gives
$$
 h^2\wp_\sigma(hz)=\wp_\tau(z)+
 \sum_{r\in A\setminus\{0\}}\left(\wp_\tau(z-r)-\wp_\tau(r)\right).
$$
The coefficients of $z^2,z^4$ on the left are
$h^4g_{2,\sigma}/20$ and $h^6g_{3,\sigma}/28$. On the right
they are algebraic over $F_\tau$ because the nonzero kernel
points are torsion. To compare quasi-periods, write
$\eta_\lambda(\omega)$ for the increment of $\zeta_\lambda$
along $\omega\in L_\lambda$, so $\eta_\lambda(1)=\eta_\lambda$.
Integrating the identity with $\zeta'=-\wp$ gives, for
$\omega=1,\tau$,
$$
 h\,\eta_\sigma(h\omega)
   =|A|\,\eta_\tau(\omega)
      +\omega\sum_{r\in A\setminus\{0\}}\wp_\tau(r).
$$
The periods $h,h\tau$ span a sublattice of finite index in
$L_\sigma$, so this proves \eqref{eq:isog}.
If two nontorsion marks are dependent under this isogeny, their
logarithms satisfy
\begin{equation}\label{eq:rel}
 z_2=r h z_1+s+t\sigma,\quad r,s,t\in\Q,\quad r\ne0.
\end{equation}
Indeed, clear the torsion by an integer and lift the resulting
identity to the plane. The lattice coefficients are locally constant.

\section{Isolation of the exceptional configurations}\label{sec:arcs}
\subsection{Changing the two periods}
We work outside the case of odd $n$ with $d=1$.
Suppose a real solution of \eqref{eq:joint} is not isolated in the
joint complex rank locus. Its analytic germ then has a
positive-dimensional component. Take a finite local projection of
that component onto a polydisk of its dimension, centered at the
image of the point. Above a general line through the center take a
curve branch through our point. Normalizing the branch gives a
nonconstant holomorphic arc. We require reality only at its center.
If $\tau,\sigma$ are both constant, then $U$ is constant and
Lemma~\ref{lem:fixed} forces the phases to be constant.
At least one modulus varies.

We may arrange that $\tau+\sigma$ is nonconstant.
To prove this, we check that the joint rank conditions are preserved
locally at a real point by the invertible substitution
\begin{equation}\label{eq:poisson}
 (\tau,\sigma,X,Y)\longmapsto
 \left(-\frac{m^2}{\tau},-\frac{m^2}{\sigma},-\frac Ym,mX\right).
\end{equation}
First work with real shape and phase parameters.
For $C=\pi(1+i\kappa)$ the Fourier transform of
$g(t)=P_n(t)e^{-Ct^2}$ is a nonzero scalar multiple of
$$
 P_n\left(\frac{\xi}{\sqrt{1+\kappa^2}}\right)
                 e^{-\pi\xi^2/(1+i\kappa)} .
$$
Indeed, transform the generating function
$e^{-Ct^2+4\pi ts-2\pi s^2}$ in $t$ by completing the square.
The new generating variable is
$-i\sqrt{1+\kappa^2}\,s/(1+i\kappa)$ and the new spatial argument
of the polynomial is $\xi/\sqrt{1+\kappa^2}$.
Comparing coefficients gives the formula.

Write $A=X+c_{jl}$.
Up to a nonzero constant, Poisson summation in \eqref{eq:M} gives
$$
 \sum_{h\in\Z}e^{2\pi iYh}g(p(A+h)/b)
   =\frac bp\sum_{r\in\Z}\widehat g((b/p)(r-Y))e^{2\pi i(r-Y)A}.
$$
Multiplying by $e^{2\pi iYA}$ only rescales rows and columns.
It leaves the phase $e^{2\pi i rX}e^{2\pi i rj/q}e^{-2\pi i rl/p}$.
For $0\le j'<q$ and $0\le l'<p$ apply the row and column
Fourier sums with characters $e^{-2\pi i p j'j/q}$ and
$e^{-2\pi i q l'l/p}$, respectively. They select
$$
 r\equiv pj'\pmod q,\quad r\equiv-ql'\pmod p,
 \quad\text{that is,}\quad r=pj'-ql'+mh .
$$
Both transforms are invertible by coprimality. Removing the
separable factor $e^{2\pi i(pj'-ql')X}$ gives the summation
phase $e^{2\pi i hmX}$. The argument of the transformed window is
$$
 (b/p)(r-Y)=bq(X'+c_{j'l'}+h),\quad X'=-Y/m.
$$
Thus $Y'=mX$, $b'=(\alpha/b)\sqrt{1+\kappa^2}$ and the new shear
is $-\kappa$. Indeed $p/b'=bq/\sqrt{1+\kappa^2}$, and
$\tau'=-m^2/\tau$. To track the common scalar, set
$$
 F_{j'l'}=\frac{1}{m}\sum_{j=0}^{q-1}\sum_{l=0}^{p-1}
  e^{2\pi i(Y(X+c_{jl})-p j'j/q-q l'l/p)}
  M_{jl}(\tau,X,Y,U).
$$
The leading coefficient of $P_n$ is $(4\pi)^n$. Restoring the
monic normalization and the Fourier factor gives
$$
 F_{j'l'}=
 e^{2\pi i(pj'-ql')X}(-i\tau)^{-1/2}
 \left(\frac{m}{\tau}\right)^n
 M_{j'l'}(\tau',X',Y',U'),
$$
where $U'=2i/(\tau'+\sigma')$ and $\sigma'=-m^2/\sigma$.
Indeed the scalar for the Gaussian is
$(b/p)(1+i\kappa)^{-1/2}=(-i\tau)^{-1/2}$, and each power of
the generating variable contributes
$-i(b/b')\sqrt{1+\kappa^2}/(1+i\kappa)=m/\tau$.
We take the square root with positive real part.

For the second matrix the new phases are $-X',Y'$ and the new
modulus is $-m^2/\sigma$. Simultaneous negation of both phases
preserves rank. To check this directly let $\tilde j,\tilde l$
be the residues of $-j,-l$ and write
$c_{\tilde j\tilde l}=-c_{jl}+\epsilon_{jl}$, where
$\epsilon_{jl}=\mathbf{1}_{j>0}-\mathbf{1}_{l>0}$. Changing $h$
to $-h-\epsilon_{jl}$ gives
$$
 M_{\tilde j\tilde l}(\tau,-X,-Y,U)
  =(-1)^n e^{2\pi iY\epsilon_{jl}} M_{jl}(\tau,X,Y,U).
$$
The extra factor separates. Applying this identity to the second
matrix gives the phases $X',-Y'$ as required.

These matrix identities extend holomorphically to a complex
neighborhood of each real configuration. Indeed the real parameters
$u,v,X,Y$ give a totally real open slice, the square roots have
local branches there, and the row and column operations stay
invertible after shrinking the neighborhood.
The image of the center is real. If $\tau+\sigma$ is a nonzero
constant, both moduli vary, and the sum after \eqref{eq:poisson}
is $-m^2(\tau+\sigma)/(\tau\sigma)$, which cannot be constant.
Thus we may assume $U=2i/(\tau+\sigma)$ varies.

\subsection{Two algebraic equations for the same parameter}
Along the arc let
$$
 z_1=\tau X+Y,\quad z_2=\sigma X-Y,\quad
 X=\frac{z_1+z_2}{\tau+\sigma},
$$
and let $P_1=[z_1]\in E_\tau$, $P_2=[z_2]\in E_\sigma$
denote the elliptic points. Only in this section are these
subscripts on $P$ used for points.
We first show that the two conditions
\begin{equation}\label{eq:dual}
 U\text{ algebraic over }\KK_\tau,\quad
 U\text{ algebraic over }\KK_\sigma
\end{equation}
are incompatible. If either modulus is fixed then $U$ would be
constant. For two isogenous varying curves, $U$ is a nonconstant
rational function of $\tau$. Algebraicity over $\KK_\tau$ would
contradict \eqref{eq:independent}. For two nonisogenous varying
curves, each triple $g_2,g_3,\eta$ has transcendence degree at most
two over $\C(U)$ by \eqref{eq:dual}. Since $\sigma=2i/U-\tau$,
$$
 \trdeg_{\C} F_\tau F_\sigma\le 1+2+2+1=6.
$$
But \eqref{eq:BT} and Lemma~\ref{lem:mono}(ii) without marks
give at least seven.

If $d\ge2$, Lemma~\ref{lem:alg} gives both conditions
\eqref{eq:dual}, so this case is complete.
Suppose $d=1$, $n$ even, and both points are torsion as germs.
Then $z_1=r_1\tau+s_1$, $z_2=r_2\sigma+s_2$ with rational
constants. These identities on a general subdisk extend to
the original arc center by analytic continuation.
There $X_0,Y_0$ are real and $\sigma_0=-\overline{\tau_0}$.
Taking imaginary and real parts gives
$r_1=r_2=X_0$ and $s_1=-s_2=Y_0$. Thus $X,Y$ are constant rational
phases along the whole arc.

For the first matrix, after the division by $\theta_c$ in
Lemma~\ref{lem:alg}, all coefficients as a polynomial in $U$
are algebraic over $\KK_\tau$. This uses the torsion assertion
for the first logarithmic derivative. The coefficient of $U^{n/2}$
in $R_n(t,U)$ is a nonzero constant since $n$ is even.
The corresponding coefficient matrix has full column rank,
being the normalized pure Gaussian matrix. Some maximal minor
therefore gives a nonzero polynomial equation for $U$ over an
algebraic extension of $\KK_\tau$. The second matrix gives the
equation over $\KK_\sigma$ by the same reasoning with $-Y$.
This is again \eqref{eq:dual}.

\subsection{At least one nontorsion point}
We are left with $d=1$, $n$ even. Set $F=F_\tau F_\sigma$.
Lemma~\ref{lem:alg} gives both elliptic points and the two
coordinates $S_1,S_2$ algebraic over $F$, since $U\in F$.
For each nontorsion mark \eqref{eq:zeta} gives the zeta value
algebraic over $F(z_1,z_2)$. If one point is torsion, its
logarithm is a rational combination of periods and its theta
logarithmic derivative is algebraic over $F$. The formula for
$S$ therefore makes $X$ algebraic over $F$, and the identity
for $z_1+z_2$ makes both logarithms algebraic over $F$.

Suppose first that both moduli vary. For nonisogenous curves the
pure field $F$ has transcendence degree at most eight. With $r$
nontorsion points, the monodromy bound is
$\trdeg_{\C} K\ge 7+2r$. For $r=1$ both logarithms are already
algebraic over $F$, giving at most eight. For $r=2$ at most two
logarithms have to be adjoined, giving at most ten. In each case
the lower bound exceeds the upper bound by one.

For isogenous curves \eqref{eq:isog} gives $\trdeg_{\C}F=4$.
If both marks are independent, adjoining both logarithms gives at
most six, while the lower bound is eight. If both marks are
nontorsion but dependent, \eqref{eq:rel} leaves only one logarithm
to adjoin, giving at most five. If just one point is nontorsion
the upper bound is four. In these last two cases a single marked
factor already gives the lower bound six.

Finally suppose $\sigma$ is constant, interchanging the factors
and replacing $Y$ by $-Y$ if necessary. Then $F=F_\tau$.
If $P_2$ is constant, $z_2$ is locally constant. The second
coordinate $S_2$ shows that $X$ is algebraic over $F$, hence so
is $z_1$. A nontorsion $P_1$ would give an upper bound four and
a lower bound six. If $P_1$ is torsion, the identity for its
logarithm at the real center makes $X_0,Y_0$ rational, so the
constant point $P_2$ is torsion as well. That case was excluded above.

If $P_2$ varies on the fixed elliptic curve and $P_1$ is nontorsion,
the upper bound is six and the lower bound eight by
Lemma~\ref{lem:mono}(iv). For a torsion $P_1$ the logarithms are
algebraic over $F$, so the upper bound is four and the lower bound
six. This rules out every arc.

We have proved isolation in the joint complex locus at every real
solution. By Lemma~\ref{lem:cusp}, the shape coordinates of the
possible exceptions lie in a compact subset of $\HH$, and both
phases are periodic. The closed real zero set there must be finite.
This proves Theorem~\ref{thm:finite}. For Corollary~\ref{cor:global},
irrational areas were treated in Section~\ref{sec:fibers}, and
\eqref{eq:degree} requires $d\le n$. On a compact subset of the
space with area below one, $1-\alpha\ge\epsilon>0$, so
$q=d/(1-\alpha)\le n/\epsilon$. Only finitely many areas remain.

\section{A finite test in the two shape coordinates}\label{sec:test}
We prove Theorem~\ref{thm:test} without taking the exceptional
lattices or any of their phases as input.

\subsection{A boundary free of zeros}
Take a rational $v_*>m$ larger than $p^2/\delta^2$, with
$\delta$ from Lemma~\ref{lem:cusp}. By the shape reduction and
the periodicity of the test, real solutions need only be sought in
$$
 I=[-m,m]\times[m/2,v_*]\times[0,1]^2 .
$$
For a reduced shape with $v>v_*$ the system is a frame.
Let $Z=(u,v,X,Y)$ in four complex coordinates. Denote by $R(Z)$
the vector of all maximal minors of both matrices in
\eqref{eq:joint}, of length $s=2\binom qp$. This map is holomorphic
on the open set $\im(u+iv)>0$, $\im(-u+iv)>0$ containing $I$.
By Section~\ref{sec:arcs}, every real zero in $I$ is isolated in
the complex zero set. The proof of isolation used no shortest-vector
restriction. There is an open neighborhood of $I$ containing no
zeros except those in $I$. Otherwise a sequence of distinct zeros
outside $I$ would have a subsequence converging to a zero in $I$.
Enlarge each of the four real intervals slightly and give each
imaginary coordinate a small interval around zero. We obtain an
open box $B$ with rational endpoints in eight real coordinates,
containing $I$, with closure in the domain of holomorphy and
$R\ne0$ on $\partial B$.

There is a complex $4$ by $s$ matrix $L$ with rational real and
imaginary parts such that $F=LR$ has no zero on $\partial B$.
At a fixed point of the boundary the equation $LR=0$ imposes
eight real constraints. On a patch with one nonzero component of
$R$, the corresponding column of $L$ is determined smoothly by
the other columns and the boundary point. Each face has dimension
at most seven, so the bad matrices are covered by countably many
smooth images of real dimension at most $8s-1$. This set has
measure zero, and the complementary condition is open by compactness.

Search over boxes, matrices, mesh refinements and precisions in
parallel. The series for $R$ and its first two derivatives have
uniform effective tails on each closed rational box of the above
type. The absolute values of the summands are bounded by a polynomial
in $|h|$ times $\exp(-c h^2+C|h|+C)$, with rational bounds
$c>0,C>0$ obtained from the box, the degree and the positive lower
bounds on $\im\tau,\im\sigma$. The polynomial $R_n$ is obtained
from the coefficients of $P_n$ by parity, so its coefficients
are computable without selecting any roots.
Finite subdivision and interval bounds thus certify a strictly
positive lower bound for $|F|$ on the boundary of some candidate.
The search terminates by existence and compactness. The argument
does not require that every unsuccessful candidate be recognized.

\subsection{Recovering all conditions after compression}
The zeros of $F$ in the interior of $B$ form a compact analytic subset of $B$,
hence a finite set $\mathcal Z$. To include multiplicities use on
$\C^4\setminus\{0\}$ the form
$$
 \Omega=c_4\,|\xi|^{-8}
 \sum_{j=1}^4(-1)^{j-1}\overline{\xi_j}\,
 d\overline{\xi_1}\wedge\cdots\wedge\widehat{d\overline{\xi_j}}
 \wedge\cdots\wedge d\overline{\xi_4}
 \wedge d\xi_1\wedge\cdots\wedge d\xi_4 .
$$
The hat omits a differential. Choose $c_4=3/(8\pi^4)$.
Indeed, the unnormalized form restricts to a unitary invariant
form on the sphere. Its value at $(1,0,0,0)$ on the positively
oriented orthonormal frame in the coordinate order
$y_1,x_2,y_2,x_3,y_3,x_4,y_4$ is $8$ for $\xi_j=x_j+iy_j$.
Since the sphere has area $\pi^4/3$, the integral of $\Omega$
is one. The form is closed off zero. In fact the holomorphic
degree is maximal and
$\sum_j\partial_{\bar\xi_j}(\bar\xi_j|\xi|^{-8})=0$.
If $H$ is a holomorphic weight on a neighborhood of $\overline B$,
the form $H F^*\Omega$ is closed away from the zeros since
the holomorphic degree of the pullback is already four. We have
\begin{equation}\label{eq:moment}
 \int_{\partial B} H F^*\Omega
  =\sum_{W\in\mathcal Z} m_W H(W),\quad m_W\in\Z_{>0}.
\end{equation}
For simple zeros excise the local preimages of small balls and
apply Stokes' theorem and change of variables. In general take
disjoint balls about the zeros and use $F-\eta$ for regular
values $\eta$ tending to zero. No preimages occur elsewhere in
$\overline B$ for sufficiently small $\eta$.
Within each ball the number of preimages is the local degree,
since an invertible complex derivative preserves real orientation.
This degree is positive. Indeed nearby fibers within the ball
are compact and analytic and therefore finite. If the maximal
rank on a neighborhood of the zero were less than four, the
constant rank theorem at a point of maximal rank there would
give a positive dimensional fiber. Hence there are full rank
points arbitrarily close to the zero. Their open images contain
regular values by Sard's theorem. The preimages in each ball
converge to the corresponding zero. Taking limits gives
\eqref{eq:moment}.

With $H=1$ approximate the integral to within $1/3$ to obtain
the integer $M=\sum m_W$ by rounding the real part.
Each face integral is computable by subdivision. The lower bound
for $|F|$ and uniform bounds on $R,F$ and their first two
derivatives give a bound on the first derivatives of the
integrand for each of the polynomial weights below.
Let $\mathbf t$ be $4+s$ indeterminates and use the bilinear
dot product. The weights
$H(Z)=(\mathbf t\cdot(Z,R(Z)))^j$, $1\le j\le M$, give the
power sums coefficient by coefficient. By Newton's identities
we recover
$$
 \Phi(T,\mathbf t)=
 \prod_{W\in\mathcal Z}\left(T-\mathbf t\cdot(W,R(W))\right)^{m_W},
$$
with empty product one. Substitute $T=\mathbf t\cdot(Z,0)$.
At a real $Z\in I$ the resulting polynomial in $\mathbf t$ is
identically zero exactly when $R(Z)=0$. Indeed one factor must
vanish identically, forcing $W=Z$ and $R(W)=0$. Conversely every
such zero is included. This step removes all extraneous zeros
introduced by compression.

Let $D(Z)$ be the sum of squares of the real and imaginary parts
of the coefficients of this polynomial for real $Z$.
Apply real quantifier elimination \cite[Theorem~2.27]{Basu} to
$$
 \exists X,Y\in\R\quad
 \left[(u,v,X,Y)\in I\ \wedge\ D(u,v,X,Y)=0\right].
$$
During elimination keep the real coefficients as free parameters
and substitute their integral expressions only afterwards.
This constructs the required polynomial sign test in $u,v$.
In particular the construction itself performs no equality
decision on arbitrary computable real constants.

\par\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}